\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{174D71}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={Testing common risk differences when most groups go unseen},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\calN}{\mathcal N}
\newcommand{\calA}{\mathcal A}
\newcommand{\calP}{\mathcal P}
\newcommand{\calD}{\mathcal D}

\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\word}{\mathcal W}
\newcommand{\Nb}{N_{\!*}}

\allowdisplaybreaks[1]
\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\title{\vspace{-2.5em}Testing common risk differences\\when most groups go unseen}
\author{Ryan Saklad}
\date{December 2026\vspace{-.6em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
Suppose a binary treatment is assigned with unknown probability within $\eta$
of one half in each of $K$ equally likely groups. How many independent
records suffice to decide whether the risk difference is the same in all
groups or has standard deviation at least $\Delta$?
Assume both success probabilities in each group lie in $[1/4,3/4]$.
For $0<\Delta\le1/1024$ we give explicit minimax rates across all widths.
For each fixed $1/2<\eta/\Delta<\sqrt2$, as $\Delta\downarrow0$,
triples determine the sparse-sample cost $K^{2/3}/\Delta^{4/3}$.
For ratios approaching $\sqrt2$ from above, the minimax rate can depend
on a joint comparison of third and fourth moments at different accuracies.
At small widths we determine the largest spread invisible in the two-
and three-visit laws of a randomly drawn table. For the entire range $K\ge2$,
$0<\Delta\le1/8$ and $0\le\eta\le1/4$, the sample size up to universal
factors is given by comparing moments through degree four of two
populations of at most 37 tables each. The dimension of this calculation
is independent of the number of groups.
\end{abstract}

\section{Why the assignment probabilities matter}

A policy may improve a binary outcome by five percentage points in every
group. It may instead improve it by ten points in half the groups and have
no effect in the rest. The overall improvement is the same. At a cost equivalent to
seven percentage points, only the second policy is worth offering to
some groups. In a study with many groups, even a sample
large enough to estimate the average improvement can contain very few
records from the same group.

Consider a particularly favorable design. Every group has the same chance
of being observed. Treatment assignment is close to a fair coin, and neither
arm has a very rare outcome. The analyst knows how far the assignment can
be from fifty-fifty, but the exact probability in each group is missing.
A small departure from balance can make a common treatment effect look
heterogeneous. The question is how many repeated observations let us tell
these explanations apart.

Here is one consequence of the results. Let the standard deviation to be
detected be $\Delta=K^{-1/24}$ and let $K$ grow. The sample size, up to
constant factors, is $K^\alpha$ with
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Ratio $\eta/\Delta$ & $0$ & $1/2$ & $1$ & $\sqrt2$ & $\sqrt2+3\Delta$ & $2$ \\
\midrule
Exponent $\alpha$ & $7/12$ & $5/8$ & $13/18$ & $3/4$ & $37/48$ & $19/24$ \\
\bottomrule
\end{tabular}
\end{center}
In every column the assignment probabilities converge uniformly to one
half. In every column the fraction of groups seen tends to zero. The two
columns at $\sqrt2$ and $\sqrt2+3\Delta$ even have the same limiting
ratio. The difference between them reflects how closely three visits
can imitate a common effect while four visits still expose variation.

The CausalSmith research record~\cite{record} specifies this experiment
and asks for a matched bound over all widths. It gives a pair test
at narrow widths, a quartic test at all widths and matching lower
bounds in several regions. We determine the
intermediate rates and the behavior at both boundaries. A consequence
is that four visits suffice for a universal moment comparison, even
when some groups are seen many more times. Throughout, a visit means
one record from the group. The analyst observes a single sample and
cannot select which group to visit next.

\subsection{Experiment and notation}

An observation is $(X,A,Y)$, where $X$ is uniform on $\{1,\ldots,K\}$,
$K\ge2$, and treatment $A$ and outcome $Y$ are signs. Write
\[
  e_i=\PP(A=1\mid X=i),\qquad
  \mu_{ai}=\PP(Y=1\mid A=a,X=i),\qquad
  g_i=\mu_{1i}-\mu_{-1,i}.
\]
Assume independent records from this law and the known restrictions
\begin{equation}\label{eq:box}
 \abs{e_i-1/2}\le\eta,\qquad
 \tfrac14\le\mu_{ai}\le\tfrac34,\qquad
 0\le\eta\le\tfrac14,\qquad 0<\Delta\le\tfrac18.
\end{equation}
A bar denotes an average over all $K$ groups. Test
\begin{equation}\label{eq:test}
 H_0:\ g_i=c\text{ for some common }c
 \qquad\text{against}\qquad
 H_1:\ \overline{g^2}-\bar g^2\ge\Delta^2 .
\end{equation}
The sample size $\Nb$ is the least integer for which a test, possibly
randomized, has rejection probability at most $1/10$ on every null model
and at least $9/10$ on every alternative. A model between the hypotheses
carries no power requirement.

These are questions about observed tables. To interpret $g_i$ causally,
assume consistency and conditional independence of treatment and the pair
of potential outcomes given the group. Then $g_i$ is the group average
causal risk difference. Conversely every allowed table has such a
completion. Draw the two potential outcomes independently with the
specified success probabilities conditional on $X$, draw $A$ independently
of them with probability $e_X$, and report the assigned outcome
\cite[observed-model lemma]{record}. The conclusions concern group means.
They give no distribution of individual causal effects.

For calculations put $U=2\eta$ and $F=1/2$. Suppress the group index.
Set $u=2e-1$, $f=\mu_1+\mu_{-1}-1$. A group is specified by
\begin{equation}\label{eq:coding}
 |u|\le U,\quad |f|+|g|\le F,\qquad
 v=\E Y=f+ug,\quad w=\E[AY]=g+uf .
\end{equation}
Here and below group-specific expectations condition on $X$.
Its joint probability vector on $\word=\{-1,1\}^2$ is
\begin{equation}\label{eq:table}
 p(a,y)=\tfrac14(1+au+yv+ayw),\qquad
 g=\frac{w-uv}{1-u^2}.
\end{equation}
Every probability is at least $1/16$ by \eqref{eq:box}. Denote the family
of these tables by $\calP_U$. At balance $AY$ already has mean $g$.
At uncertain balance its mean is shifted by $uf$. The exact residual for
a proposed effect $c$,
\[
 w-uv-c(1-u^2)=(1-u^2)(g-c),
\]
is quadratic in observable means. Squaring it suggests a test based on
four observations from a group. The issue is when fewer suffice.

\subsection{Explicit rates}

Use $a\lesssim b$ to denote $a\le Cb$ with a positive universal constant,
and $a\asymp b$ for both inequalities. Define
\[
 R_2=\frac{\sqrt K}{\Delta^2},\qquad
 R_3=\frac{K^{2/3}}{\Delta^{4/3}},\qquad
 R_4=\frac{K^{3/4}}{\Delta}.
\]
More generally put $R_r(b)=(K^{r-1}/b^2)^{1/r}$ for a positive moment gap $b$,
with $R_r(0)=+\infty$. Thus $R_r$ without an argument means
$R_r(\Delta^2)$ for $r=2,3,4$. A reciprocal of zero in a minimum also
means $+\infty$.

\begin{theorem}[The transitions]\label{thm:rates}
Under \eqref{eq:box}, $\Nb\asymp R_2$ if $K\Delta^4\le1$.
For $0<\Delta\le1/1024$ the following additional formulas hold, including
when $K\Delta^4\le1$.
\begin{enumerate}
\item If $0\le U\le 2\Delta$, set
$G=U/(1+U)^2$ and $\delta_2=(\Delta^2-G^2)_+$. Then
\begin{equation}\label{eq:first}
 \Nb\asymp R_2+\min\left\{\frac{\sqrt K}{\delta_2}, R_3\right\}.
\end{equation}
\item If $2\Delta\le U\le 2\sqrt2\Delta$, set
$\delta_3=\Delta^2-U^2/8+\Delta^3$. Then
\begin{equation}\label{eq:second}
 \Nb\asymp R_2+\min\left\{\frac{K^{2/3}}{\delta_3^{2/3}}, R_4\right\}.
\end{equation}
\item If $2\sqrt2\Delta\le U\le 2\sqrt2\Delta(1+U)$, put
\[
 A=\frac{1}{1+(1-U)^2},\quad t=\frac{4\Delta^2(1+U)^2}{U^2},\qquad
 B_*=\frac{U}{2(1+U)} .
\]
Here $t=\Delta^2/B_*^2\ge 1/2$. Define
\[
 b=(\Delta^2-A B_*^2)_+,\quad
 d=\Delta^2-B_*^2/2,\quad e=\Delta^2+t-1/2 .
\]
Then
\begin{equation}\label{eq:short}
 \Nb\asymp R_2+\min\big\{R_4,\ R_3(b),\
                       \max\{R_3(d),R_4(e)\}\big\}.
\end{equation}
\item If $U/(2(1+U))\ge\sqrt2\Delta$, then
$\Nb\asymp R_2+R_4$.
\end{enumerate}
\end{theorem}

Fix $\rho=\eta/\Delta$. As $\Delta\downarrow0$, uniformly in $K$,
the rates for $\rho<1/2$, $1/2<\rho<\sqrt2$ and $\rho>\sqrt2$
are respectively $R_2$, $R_2+R_3$ and $R_2+R_4$. Both the constants
and the cutoff on $\Delta$ may depend on $\rho$. Indeed, in
\eqref{eq:first} we have $G/\Delta=2\rho/(1+2\rho\Delta)^2\to2\rho$,
so $\delta_2$ is comparable to $\Delta^2$ below $1/2$ and eventually
zero above it. In \eqref{eq:second},
$\delta_3/\Delta^2=1-\rho^2/2+\Delta$. For $\rho>\sqrt2$ the last
case applies once $\rho/(1+2\rho\Delta)\ge\sqrt2$.
At the two critical ratios the formulas become
\begin{align}
  \eta=\Delta/2 &: \quad
   \Nb\asymp R_2+\min\{\sqrt K/\Delta^3,R_3\}, \label{eq:leftcrit}\\
  \eta=\sqrt2\Delta &: \quad
   \Nb\asymp R_2+\min\{K^{2/3}/\Delta^2,R_4\} . \label{eq:rightcrit}
\end{align}
Indeed, $1-(1+\Delta)^{-4}\asymp\Delta$ at the first ratio. The
$\Delta^3$ term in the second gap matters at the second ratio. Equation~\eqref{eq:short} concerns an interval of width $O(\Delta^2)$
in $U$. The three terms in its minimum describe three ways to find a
discrepancy. One can pay for the universal quartic comparison or exploit
a positive gap $b$ on triples. A third option is to look for a larger
discrepancy $d$ on triples and a discrepancy $e$ on quadruples. Each pair
of candidate populations must violate at least one of these latter
comparisons up to constants whenever this option improves the rate.
In the example $\eta=\sqrt2\Delta+3\Delta^2$,
$t=1/2+\Delta/\sqrt2+O(\Delta^2)$ whereas
$A=1/2+\sqrt2\Delta+O(\Delta^2)$. Then $b=0$, $d\asymp\Delta^3$
and $e\asymp\Delta$. For $\Delta=K^{-1/24}$ the third option gives
$\max\{K^{3/4},K^{37/48}\}$, explaining the extra column.

\subsection{A comparison with a fixed number of variables}

A \emph{population} is a probability law on valid tables. It is a device
for comparing two possible explanations of the data. It need not put
mass $1/K$ on its atoms. Compare populations $\nu,\lambda$ with
$g=c$ under $\nu$ and $\Var_\lambda(g)\ge\Delta^2$. Write $\E_0,\E_1$
for expectation under them. Define the largest absolute gap in a
monomial of the observable coordinates by
\begin{equation}\label{eq:monomials}
 d_r=\max_{|\alpha|\le r}\abs{(\E_1-\E_0)m_\alpha},\qquad
 m_\alpha(u,v,w)=u^{\alpha_1}v^{\alpha_2}w^{\alpha_3}.
\end{equation}
Each such monomial can be observed in expectation by multiplying
selected signs from $r$ visits to one group. The next theorem says that
the first four orders completely determine the testing rate.

\begin{theorem}[Four orders suffice]\label{thm:four}
Throughout \eqref{eq:box}, let $n_4$ be the least positive integer $n$
such that $n\ge R_2$ and, for every such pair $\nu,\lambda$ with at most
$37$ tables each, there is an $r\in\{1,2,3,4\}$ for which
\begin{equation}\label{eq:four}
                 n^r d_r^2\ \ge\ K^{r-1}.
\end{equation}
Then $\Nb\asymp n_4$ with universal constants.
\end{theorem}

Both populations and the certifying order can depend on the proposed
budget. The fourth order by itself always works at cost $O(R_2+R_4)$.
The gain from smaller orders depends on how accurately populations
can match all four simultaneously. The count $37$ comes from an ordinary
finite moment representation. We do not claim it is minimal.

For rational inputs, $n_4$ can in principle be computed in time polynomial
in the input bit length by a fixed-dimensional real algebraic decision
algorithm. This is a complexity statement about the rate, with potentially
large constants. We give details after the proof in Section~\ref{sec:four}.

\paragraph{Proof strategy.}
We first compare the experiments through word probabilities, retaining
all orders. The resulting grid criterion already works for the entire
parameter range and supplies the error guarantees for our tests.
We then analyze the degree-two and degree-three comparisons sharply.
In the short interval of \eqref{eq:short} a fourth moment of the outcome
mean supplies the missing constraint. Those results imply
Theorem~\ref{thm:four} for small signals. A direct tail bound handles
the rest.

\section{A direct criterion from all visit counts}\label{sec:criterion}

For a law $\nu$ on tables in $\calP_U$ let
\[
 M_r(\nu)=\E_{p\sim\nu}p^{\otimes r},\qquad r\ge1.
\]
Draw one unobserved table from $\nu$, then draw $r$ independent
treatment--outcome pairs from that table. Their ordered word has law
$M_r(\nu)$. Selecting a group uniformly from a fixed array and omitting
its label gives the special case where all table weights are multiples
of $1/K$. With labels retained, the exact one-record law identifies
every table of a fixed array via $p_i(a,y)=K\PP(X=i,A=a,Y=y)$.
For $1\le n\le K$ compare the vectors by
\begin{equation}\label{eq:distance}
 \calD_n(\nu,\lambda)^2
    =K\sum_{r=1}^{n}\left(\frac{n}{rK}\right)^r
       \norm{M_r(\nu)-M_r(\lambda)}_2^2 .
\end{equation}
We use the same distance on arbitrary lists of vectors of these lengths.
The factor $K(n/(rK))^r$ reflects the number of groups seen $r$ times,
up to factors exponential in $r$. Changing the sample size by a constant
absorbs those factors.

Here is an explicit finite recipe. Use lattice spacing $1/(64K)$ in
each of $u,f,g$ and retain the points satisfying \eqref{eq:coding}.
Form the two lists $\calN$ and $\calA$ of uniform laws on $K$ such
points, allowing repeated entries, that satisfy $H_0$ and $H_1$ respectively.
For each $n=1,\ldots,K-1$ ask whether
\begin{equation}\label{eq:gate}
   \calD_n(\nu,\lambda)^2\ge1024
   \qquad\text{for every }\nu\in\calN,\ \lambda\in\calA .
\end{equation}
Take $L$ to be the first passing $n$, or $K$ if none passes.
All the loops are finite and use just arithmetic and comparisons given the
parameters. There is no optimization over tests. One can sum words by
their four symbol counts with the multinomial multiplicities.

\begin{theorem}[A lattice calculation]\label{thm:criterion}
For all parameters in \eqref{eq:box},
\begin{equation}\label{eq:global}
    \Nb\asymp R_2+L .
\end{equation}
One may stop the sum in \eqref{eq:distance} at
$\min\{n,\lceil\log_2(16K)\rceil\}$ without changing this conclusion.
\end{theorem}

This is an evaluable rate formula. We make no claim that enumeration of
the lists is fast. For the simple rate formulas in Theorem~\ref{thm:rates}
we bypass enumeration by exhibiting statistics and hard pairs of laws.
The following proofs use the original fixed number of records throughout.

\subsection{Rounding without reducing heterogeneity}

\begin{lemma}\label{lem:grid}
For every empirical law on $K$ tables under either hypothesis there
is a law in the corresponding lattice list at distance at most one
simultaneously for all $n\le K$.
\end{lemma}
\begin{proof}
Let $h=1/(64K)$. Round $g_i$ to the next lattice point upwards when
$g_i\ge\bar g$ and downwards otherwise. The endpoints $\pm1/2$ are
lattice points. A constant value stays constant. With changes $b_i$,
the increase in variance is
\[
  2\overline{(g-\bar g)b}+\overline{b^2}-\bar b^2\ \ge\ 0.
\]
Round $u_i$ towards zero. Round $f_i$ towards zero and, if necessary,
clip its magnitude at $1/2-|g_i+b_i|$. This endpoint is on the lattice,
so all three changes have size at most $h$. The change in the table
in $\ell_1$ is at most $3h$, by changing first the treatment probability
and then the two conditional outcome probabilities. Telescoping a product
gives a change at most $3rh$ in $\ell_1$ for a word law of length $r$,
also after averaging. Its $\ell_2$ change is no larger. Thus the squared
distance is at most
$9Kh^2\sum_{r\ge1}r^2/r^r<1$, using
$\sum_{r\ge1}r^2/2^r=6$ for the tail.
\end{proof}

\subsection{Estimating many word laws at once}

\begin{lemma}\label{lem:estimate}
If \eqref{eq:gate} holds at $n$, then $16n$ records suffice.
The implication also holds for the truncated sum.
\end{lemma}
\begin{proof}
For order $r$ divide the first $r m$ records into $r$ disjoint batches
of size $m=\lfloor16n/r\rfloor$. Batches can be reused at other orders.
For batch $b$, group $i$ and symbol $a\in\word$, let $Z_{bi}(a)$ be
$K/m$ times the number of occurrences of $(i,a)$ in that batch. Write
$p_i$ for the true table and $\pi$ for the empirical law of the $K$
true tables. Estimate $M_r(\pi)$ by
\[
 \widehat M_r=\frac1K\sum_{i=1}^K\bigotimes_{b=1}^r Z_{bi}.
\]
The estimator is unbiased by independence of batches. Direct counting
of equal and unequal pairs of sample positions gives
\[
 \E\norm{Z_{bi}}_2^2=\frac Km+(1-1/m)\norm{p_i}_2^2,\qquad
 \E[Z_{bi}(a)Z_{bj}(a)]=(1-1/m)p_i(a)p_j(a)\quad(i\ne j).
\]
For each word the terms at distinct groups thus have nonpositive
covariance. Summing the diagonal second moments over words and factoring
over batches gives
\[
 \E\norm{\widehat M_r-M_r(\pi)}_2^2
       \le \frac1K(1+K/m)^r.
\]
Since $m\ge15n/r$ and $n\le K$,
\[
 \E\calD_n(\widehat M,\pi)^2
    \le \sum_{r=1}^n(1/r+1/15)^r
    \le \frac{16}{15}+\sum_{r\ge2}(17/30)^r<2.
\]
This step uses no independence across orders.

Reject when the distance from $\widehat M$ to the closest list member
in $\calN$ is at least $16$. The true list of word laws under $H_0$
lies within one of $\calN$. Under $H_1$ it lies within one of $\calA$
and hence at distance at least $31$ from $\calN$. Here we used
Lemma~\ref{lem:grid} and the triangle inequality. Either error requires
$\calD_n(\widehat M,\pi)\ge15$ and so has probability at most $2/225$.
\end{proof}

\subsection{A converse from the same distances}

A small distance between two population laws of tables does not by
itself put the empirical array under the right hypothesis. In particular,
an alternative population may be exactly on the variance boundary. We
first move it slightly into the alternative, before drawing the $K$
tables.

\begin{lemma}\label{lem:lower}
Suppose $K\ge4096$, $1\le n\le K$, and there are two laws of tables
$\nu,\lambda$ in $\calP_U$ such that $g$ is constant under $\nu$,
$\Var_\lambda(g)\ge\Delta^2$ and
$\calD_n(\nu,\lambda)^2\le1025$. Then
$\Nb>10^{-8} n$. The laws may have arbitrary finite supports and weights.
\end{lemma}
\begin{proof}
With probability $\rho=50/\sqrt K$ replace a draw from $\lambda$ by
one of the two tables $u=f=0,\ g=\pm1/2$ with equal probabilities.
Write $\lambda'$ for this new law. The between-component variance is
nonnegative, so
\[
 \Var_{\lambda'}(g)\ge\Delta^2+\rho(1/4-\Delta^2)
                  \ge\Delta^2+11/\sqrt K.
\]
On drawing $K$ tables independently, the empirical averages of $g$ and
$g^2$ are each within $5/\sqrt K$ of their means with joint probability
at least $1-(1/4+1/16)/25>0.98$, by Chebyshev's inequality. Squaring a
mean in $[-1/2,1/2]$ changes it by at most the size of its perturbation
within that interval. Thus the sampled array obeys $H_1$ with probability
at least $0.98$. Every array under the independent $\nu$ prior obeys $H_0$.

Each moment vector of $\lambda$ changes by at most $2\rho$ in Euclidean
norm. From $(x+y)^2\le2x^2+2y^2$ and $\sum_{r\ge1}r^{-r}\le2$,
\begin{equation}\label{eq:move}
  \calD_n(\nu,\lambda')^2\le2\cdot1025+16K\rho^2<43000 .
\end{equation}
This bound controls the observation laws even though changing the prior
on all $K$ hidden cells can be a large perturbation in total variation.

Let $P,Q$ be the two laws of $m$ records integrated over the independent
draws of the $K$ tables from $\nu,\lambda'$. Given all the labels, the
conditional law of the symbols factors by group. Group $i$ contributes
$M_{r_i}$ with $r_i$ its visit count. For probability vectors $a,b$ let
$H^2(a,b)=\sum_j(\sqrt{a_j}-\sqrt{b_j})^2$. Cauchy--Schwarz gives
$\TV^2\le H^2$, where $\TV=\norm{a-b}_1/2$.
Since $H^2=2(1-\sum_j\sqrt{a_jb_j})$, multiplication of affinities
makes squared Hellinger distance subadditive over products. It averages
over the common law of the labels. When $r_i=r\ge1$, each comparison
probability is at least $16^{-r}$ by \eqref{eq:table}, so the contribution
is at most $16^r\norm{M_r(\nu)-M_r(\lambda')}_2^2$. Groups never seen
contribute zero. Consequently
\begin{align}
 \TV(P,Q)^2
 &\le K\sum_{r=1}^{m}\binom mr (16/K)^r
             \norm{M_r(\nu)-M_r(\lambda')}_2^2 \label{eq:tv}\\
 &\le (48m/n)\calD_n(\nu,\lambda')^2
              \qquad (48m\le n). \nonumber
\end{align}
Indeed each visit count has the binomial law with success probability
$1/K$ and $\binom mr\le(3m/r)^r$. At $m\le10^{-8}n$ this gives
$\TV<1/4$ by \eqref{eq:move}. Any successful randomized test would have
a gap in its two integrated rejection probabilities of at least
$0.98\cdot0.9-0.1>1/4$. This is impossible. Equivalently, conditioning
the second prior on the alternative changes its observation law by at
most $0.02$ in total variation.
\end{proof}

\subsection{The two endpoint costs}

For completeness we prove the endpoint bounds from CausalSmith~\cite{record}
by a fixed-sample argument. The lower proof uses paired perturbations
as in Paninski~\cite{paninski}. In the upper proof a quadratic in the
unknown common effect replaces the need to estimate it in a preliminary
sample.

\begin{lemma}\label{lem:endpoints}
For all parameters in \eqref{eq:box},
$R_2\lesssim\Nb\lesssim R_2+R_4$.
\end{lemma}
\begin{proof}
\emph{Lower bound.}
Take the uniform table in every group as null. Split
$2d=2\lfloor K/2\rfloor$ groups into pairs, choose independent fair signs
$s_j$ and assign $u=f=0$ and opposite effects $2\Delta s_j,-2\Delta s_j$
within pair $j$. One unpaired group, if present, stays neutral.
The spread squared is $(2d/K)4\Delta^2\ge\Delta^2$. For two independent
sign vectors $s,s'$ the expected product of their one-record likelihood
ratios under the null is
$1+(8\Delta^2/K)\sum_{j=1}^d s_js'_j$, by \eqref{eq:table}.
Taking $m$ records, averaging and using $1+x\le e^x$ gives for the
mixture likelihood ratio $Z$
\[
  \E_0 Z^2\le\cosh(8m\Delta^2/K)^d
              \le\exp(16m^2\Delta^4/K).
\]
The last inequality follows term by term from
$\cosh x\le\exp(x^2/2)$. If $m\le R_2/10$, total variation from the
null is at most $\tfrac12(\E_0 Z^2-1)^{1/2}<1/4$, proving the claim.

\emph{Upper bound.}
For symbols $z=(a,y),z'=(a',y')$, put
\[
 B_c(z,z')=\tfrac12(a-a')\{y-y'-c(a-a')\},\qquad
 d_i(c)=(1-u_i^2)(g_i-c).
\]
Two independent symbols from group $i$ give $\E B_c=d_i(c)$.
Take four independent batches of size $m$, numbered $1$ to $4$.
For batches 1 and 2 estimate $d_i(c)$ by
\[
 D_i(c)=\frac{K^2}{m^2}
 \sum_{s,t=1}^{m}\ind\{X_{1s}=X_{2t}=i\}\,B_c(Z_{1s},Z_{2t}),
\]
where $Z_{bs}=(A_{bs},Y_{bs})$. Let $D'_i$ be the corresponding
quantity for batches 3 and 4. The random quadratic
$\widehat Q(c)=\overline{D(c)D'(c)}$ estimates
\[
 Q(c)=\overline{d(c)^2},\qquad
 \tfrac9{16}\{b+(c-c_*)^2\}\le Q(c)\le b+(c-c_*)^2 ,
\]
where $c_*=\bar g$ and $b=\overline{g^2}-\bar g^2\le1/4$.
Indeed, $(1-u_i^2)^2\in[9/16,1]$ in every group.
Here $b=0$ on $H_0$ and $b\ge\Delta^2$ on $H_1$.
Reject exactly when
$\min_{|c|\le1/2}\widehat Q(c)>\Delta^2/4$.

We give the variance details because a bound uniform in $c$ at a fixed
absolute accuracy would lose the dense rate. For $|c|\le2$,
$|B_c|\le6$. Write $t=K/m+(K/m)^2$. The terms in $\E D_i^2$ from
two disjoint pairs of positions total at most $d_i^2$. Those sharing one
position total at most $72K/m$ since three labels must agree with $i$.
Those sharing both contribute at most $36K^2/m^2$. For $i\ne j$,
overlapping positions are impossible and
$\E D_i D_j=(1-1/m)^2d_i d_j$. After multiplication across the
independent batch pairs, the cross covariances are nonpositive. Hence
\begin{equation}\label{eq:densevar}
  \E\widehat Q(c)=Q(c),\qquad
  \Var\widehat Q(c)\le \{144t\, Q(c)+(72t)^2\}/K .
\end{equation}

Take $m\ge10^9(R_2+R_4)$. Then $t^2/K\le4\cdot10^{-18}\Delta^4$
and $t/K\le2\cdot10^{-9}\Delta^2$. Put $h^2=b+\Delta^2$ with $h>0$.
At $c=c_*,c_*\pm h$ we have $|c|\le2$ and $Q(c)\le2h^2$. By
\eqref{eq:densevar}, Chebyshev's inequality and a union bound, with
probability greater than $0.99$ the error at all three points is at most
$h^2/32$. For a quadratic $q(z)$ bounded in absolute value by $1$ at
$0,\pm1$, its constant, linear and quadratic coefficients are bounded by
$1,1,2$ respectively. Since $|z|\le(1+z^2)/2$, interpolation at
$z=(c-c_*)/h$ gives
\[
 |\widehat Q(c)-Q(c)|\le\frac{3}{32}\{b+\Delta^2+(c-c_*)^2\}
 \quad\text{for every }c.
\]
At $c_*$ the test accepts on $H_0$. On $H_1$ this bound and
the lower inequality for $Q$ put the entire quadratic strictly above $\Delta^2/4$.
Rounding the batch size up completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
If $K\Delta^4\le1$, then $R_4\le R_2$ and $L\le K\le R_2$.
Apply Lemma~\ref{lem:endpoints}. Otherwise $K\ge4096$ and
$R_4\le K$. For $L<K$ use Lemma~\ref{lem:estimate} at $n=L$.
For $L=K$ use the endpoint test. Unused records can always be discarded.
At any smaller sample size for which neither test is used, a rule that
always accepts has valid size.

For the converse use Lemma~\ref{lem:endpoints} and, if $L>1$,
Lemma~\ref{lem:lower} at $n=L-1$ with a failing pair in \eqref{eq:gate}.
The latter lemma also applies when only the truncated sum fails. The
omitted terms are bounded by $4K\sum_{r>\lceil\log_2(16K)\rceil}2^{-r}
\le1/4$, since probability vectors have norm at most one. This proves
both versions.
\end{proof}

\section{Reading the rates from low-order moments}\label{sec:reading}

Return to the two populations and gaps $d_r$ of \eqref{eq:monomials}.
Orthogonality of the four sign characters relates these gaps to the
same-group word probabilities.

\begin{lemma}\label{lem:characters}
For every $r\ge1$,
\[
 2^{-r}d_r\le\norm{M_r(\lambda)-M_r(\nu)}_2\le d_r .
\]
Consequently, if $d_r\gtrsim\delta>0$ for every such pair for some
$r\le4$, then
\begin{equation}\label{eq:polyrate}
  \Nb\lesssim R_2+K^{1-1/r}\delta^{-2/r}.
\end{equation}
\end{lemma}
\begin{proof}
Expand \eqref{eq:table} in each slot with the four characters
$1,a,y,ay$. In the difference of word probabilities the coefficient of
each product character is $4^{-r}$ times the difference of its associated
moment. Every monomial of degree at most $r$ occurs, padding with ones.
The squared Euclidean norm equals $4^{-r}$ times the sum of the $4^r$
squared moment differences, which proves the inequalities.

A gap $\delta$ in a polynomial of degree at most $r$ whose coefficients
have bounded absolute sum suffices for this condition. The polynomial and even the order
can depend on the two laws. More precisely, suppose every pair has
some $r\le4$ meeting \eqref{eq:four} at a common budget $n\ge1$.
At $n'=C n$ the corresponding term of \eqref{eq:distance} is at least
$(C/(4r))^r$ as soon as $n'\ge r$. Take a universal integer $C$ large
enough to exceed the threshold $1024$ in every case. Thus $L\le Cn$,
also if $Cn\ge K$. Theorem~\ref{thm:criterion} now gives
$\Nb\lesssim R_2+n$, which includes \eqref{eq:polyrate}.
\end{proof}

For lower bounds we will exhibit concrete laws with $d_1=0$. If $d_2$
is at most a constant times $\delta$ and $d_r\lesssim\Delta^2$ for all
$r\ge3$, then for $n\le K/2$,
\begin{equation}\label{eq:low2}
  \calD_n^2\lesssim
     K\left\{(n/K)^2\delta^2+(n/K)^3\Delta^4\right\}.
\end{equation}
If instead $d_2=0$, $d_3\lesssim\delta$ and
$d_r\lesssim\Delta^2$ for $r\ge4$, then
\begin{equation}\label{eq:low3}
  \calD_n^2\lesssim
     K\left\{(n/K)^3\delta^2+(n/K)^4\Delta^4\right\}.
\end{equation}
Both follow by geometric summation. When $K\Delta^4\ge1$,
$R_2\le R_3\le R_4\le K$. In \eqref{eq:low2} take $n$ to be a small
constant times $\min\{\sqrt K/\delta,R_3\}$, rounded down. In
\eqref{eq:low3} use $\min\{K^{2/3}/\delta^{2/3},R_4\}$. These choices
make the distances bounded as required by Lemma~\ref{lem:lower}.
If the rounded value is zero, the same order bound follows from
$\Nb\ge1$. In both cases we retain the lower bound $R_2$ as well.

\section{Exactly how much variation pairs can hide}\label{sec:pairs}

\begin{proposition}\label{prop:pairs}
For $0\le U\le1/16$, the greatest standard deviation of $g$ in any
population of tables that matches the two-observation law of a population
with a common effect is
\[
 G=\frac{U}{(1+U)^2}.
\]
More quantitatively, when $\Delta>G$ the two populations in
Section~\ref{sec:reading} have $d_2\gtrsim\Delta^2-G^2$.
\end{proposition}

\begin{proof}
Fix the common null effect $c$. Write
\[
 d=g-c,\quad h=w-c=d+uf,\qquad V=v-uc=f+ud .
\]
Then $h-uV=(1-u^2)d$. We first give separating quadratics. The
constraint $|f|+|g|\le1/2$ is responsible for the denominator
$(1+U)^2$ in $G$.

\emph{Small common effect.}
Assume $|c|\le1/4$ and set
\[
 P=h^2-U^2V^2-2Uc(h-uV),\qquad
 W=(1+U)^2,\qquad A_0=(1-U^2)W/2 .
\]
On the null $P=(u^2-U^2)f^2\le0$. We prove at every table
\begin{equation}\label{eq:point}
 P\ge A_0(d^2-G^2).
\end{equation}
Put $x=|u|$, $s=|f|$, $t=|d|$. Expanding gives
\[
 P=(1-U^2u^2)d^2+2u(1-U^2)fd
       -(U^2-u^2)f^2-2Uc(1-u^2)d .
\]
If $s\le1/8$ this is at least $(1-U^4)t^2-\tfrac34Ut-U^2/64$.
Since $1-U^4-A_0\ge2/5$ and $A_0/W^2\ge2/5$ on the specified interval,
the difference from the right side of \eqref{eq:point} is at least
\[
 \tfrac25(t^2+U^2)-\tfrac34Ut-U^2/64\ge0 .
\]

If $s\ge1/8$, bound $ufd\ge-xst$ and split $-x=-U+(U-x)$.
Use $s\le1/2-|g|$ and $t|g|\ge dg=d^2+cd$ in the term involving $-U$.
Collecting terms gives
\begin{align*}
 P&\ge(1-U^2)(Wt^2-Ut)\\
 &\quad +(U-x)\{(U+x)(U^2t^2-s^2-2Ucd)+2(1-U^2)ts\}.
\end{align*}
With $z=(U-x)s\ge0$, the second line is at least
\[
 z^2+z\{2(1-9U^2)t-2Us\}
 \ \ge\ z^2+z(Wt-U)\ \ge\ -(Wt-U)^2/4 .
\]
Indeed, $2U|cd|\le Ut$, $(U+x)Ut\le16U^2st$ and
$2(1-9U^2)\ge W$. Finally
\[
 (1-U^2)(Wt^2-Ut)-(Wt-U)^2/4
  =A_0(t^2-G^2)+(A_0-W^2/4)(t-G)^2 .
\]
Since $A_0\ge W^2/4$, this proves \eqref{eq:point}.

\emph{Large common effect.}
For $|c|\ge1/4$ use $P'=h^2+U^2 V^2$. On the null
$|f|\le1/4$, so $P'\le U^2/8$. At every table
\[
  P'\ge(h-uV)^2/2\ge(1-U^2)^2d^2/2 .
\]
As $(1-U^2)G\ge U/2$, the gap in expectation is at least
$(1-U^2)^2(\Delta^2-G^2)/2$. In the previous case the gap is at least
$A_0(\Delta^2-G^2)$, since $\E_1 d^2\ge\Var_1(g)$.
Both polynomials have bounded coefficients. This proves the quantitative
statement and the upper bound on matchable spread.

\emph{Attainment.}
Take independent fair signs $a,b$. With $t=U$ and $D=G$, set
\begin{equation}\label{eq:pairlaw}
\begin{array}{c|ccc}
 &u&f&g\\\hline
 \text{alternative}&ta&(F-D)b&-Dab\\
 \text{null}&ta&(F-(1+t)D)b&0 .
\end{array}
\end{equation}
Both tables are admissible, $v=(F-(1+t)D)b$ in both populations, and
the two $w$'s are $(tF-(1+t)D)ab$ and $t(F-(1+t)D)ab$ respectively.
The signs kill every mixed second moment and every first moment.
The only possible difference through degree two is
\begin{equation}\label{eq:w2}
  (\E_1-\E_0)w^2=(1-t^2)D\{(1+t)^2D-t\}.
\end{equation}
This vanishes at the stated values. The alternative standard deviation
is $G$, including the degenerate case $U=0$.
\end{proof}

For \eqref{eq:first} we also need a lower bound when matching is
imperfect. Use \eqref{eq:pairlaw} with $t=U$ and
$D=\max\{\Delta,G\}$. The variance is at least $\Delta^2$, and the
tables remain admissible since $D\le2\Delta$. Formula \eqref{eq:w2}
is $(1-U^2)(1+U)^2D(D-G)\le4\delta_2$.
Every pure $v$ moment agrees and an odd total number of
$u,w$ factors gives expectation zero by flipping $a$. Any remaining
difference contains at least two factors of size $O(\Delta)$ since
$D,U\le2\Delta$, and all other factors have magnitude at most one.
Hence \eqref{eq:low2} applies with $\delta=\delta_2$.

\section{Exactly how much variation triples can hide}\label{sec:triples}

The adjusted residual $h-uV$ in Section~\ref{sec:pairs} has degree
two. Multiplying it by $h$ uses just one extra visit. We also exploit
the limit on how large the baseline can be at a nonzero risk difference.
Both ingredients are needed for the exact boundary. In this section put
\[
 \ell=1-U,\qquad A=\frac{1}{1+\ell^2},\qquad B_*=\frac{U}{2(1+U)}.
\]

\begin{proposition}\label{prop:triples}
For $0\le U\le1/256$, the largest population standard deviation of $g$
that can match a common effect through three observations is
$\sqrt A\,B_*$. For $0<U\le1/256$,
\begin{equation}\label{eq:sharp3}
                 (\Delta^2-A B_*^2)_+\ \lesssim\ d_3 .
\end{equation}
In particular, when $U^2\le8\Delta^2$ the right side controls
$\Delta^2-U^2/8+\Delta^3$ up to a universal factor.
\end{proposition}

\begin{proof}
At $U=0$ the matching assertion follows from Proposition~\ref{prop:pairs}.
For $U>0$, fix the common effect $c$ and use normalized coordinates
\begin{gather*}
 z=c/F,\quad s=|z|,\quad X=u/U,\quad V=(v-uc)/F,\\
 H=(w-c)/(UF),\qquad D=H-XV=\frac{(1-u^2)(g-c)}{UF}.
\end{gather*}
Here $X$ always denotes the normalized imbalance and $V$ has been
rescaled from Section~\ref{sec:pairs}. Under the null $H=XV$ and
$|V|\le1-s$, so that
\[
 HD=D=0,\qquad V^2-H^2-(1-s)^2(1-X^2)\le0 .
\]
These three expressions are polynomials of degree at most three in
$u,v,w$. Their coefficient absolute sums are at most $256/U^2$, as
follows by expanding the definitions and using $|c|\le1/2$.
In the rest of the proof, expectations without a subscript are under
the alternative. Put
\[
 a=\E X^2,\quad J=\E H^2,\quad q=\E D^2,\qquad \eps=256d_3/U^2 .
\]
Then
\begin{equation}\label{eq:twoineq}
 \E HD\le\eps,\qquad |\E D|\le\eps,\qquad
 \E(V^2-H^2)\le(1-s)^2(1-a)+\eps .
\end{equation}

\emph{Near equality.}
Since $|X|\le1$ and $|V|\le1+Us$, the identity
$q=\E X^2V^2-J+2\E HD$ gives
\begin{equation}\label{eq:split}
 q\le(1-s)^2(1-a)+3\eps,\qquad
 q\le a+3Us-J+2\eps .
\end{equation}
It suffices to consider $q\ge\ell^2/2+3\eps$ since otherwise
$(1+\ell^2)q\le\ell^2+6\eps$. In this case $1-a\ge0.49$ by the
first inequality. Adding the two and using $(1-s)^2\le1-s$ gives
$(0.49-3U)s+J\le1-\ell^2\le 2U$. In particular,
\begin{equation}\label{eq:near}
                s\le5U,\qquad J\le3U,\qquad 1-a\ge0.49 .
\end{equation}

\emph{A pointwise comparison.}
Let $x=|X|$ and $T=XV-UH-\ell z$. The arm constraint gives
\begin{align*}
 T&=\ell X f/F-(1-Ux^2)g/F+U(1-x^2)z,\\
 |T|&\le\ell x+(1-x)\{(1+Ux)|g|/F+2Us\}\\
    &\le\ell x+(1-x)U(7+2|H|).
\end{align*}
The last line uses $|g|/F\le s+U(1+|H|)$ and \eqref{eq:near}.
Squaring yields
\begin{equation}\label{eq:T}
 T^2-\ell^2 X^2\le(1-X^2)(9U+2UH^2).
\end{equation}
Indeed $2x(1-x),(1-x)^2\le1-x^2$, and $7+2|H|\le8+H^2$ while
$(7+2|H|)^2\le98+8H^2$. When $|V|\ge1/2$, \eqref{eq:T} gives
$T^2\le\ell^2 X^2+\ell^2(1-X^2)V^2+\ell^2 H^2/2$.
When $|V|<1/2$, use $T^2\le2X^2 V^2+4U^2 H^2+4\ell^2z^2$.
Combining and shifting back, with $XV-UH=\ell H-D$, gives
\[
 (XV-UH)^2\le\ell^2\{X^2+(1-X^2)V^2+H^2\}-2\ell zD+5s^2.
\]
Here $2\ell^2 z H-\ell^2 z^2\le\ell^2 H^2/2+\ell^2 s^2$.

To see why this comparison works, expand
\begin{align*}
 &(1+\ell^2)D^2-2(\ell+\ell^2)HD-\ell^2(X^2+V^2-H^2)\\
 &\hspace{30mm}=(XV-UH)^2-\ell^2\{X^2+(1-X^2)V^2+H^2\}.
\end{align*}
Taking expectations and applying \eqref{eq:twoineq},
\[
 (1+\ell^2)q
   \le\ell^2\{1-(2s-s^2)(1-a)\}+5s^2+7\eps
   \le\ell^2+7\eps .
\]
The last inequality uses \eqref{eq:near}. Since
\begin{equation}\label{eq:qfloor}
 q\ge 4(1-U^2)^2\Delta^2/U^2=\ell^2\Delta^2/B_*^2 ,
\end{equation}
this proves \eqref{eq:sharp3} and the upper bound on matchable spread.
For the last assertion put $L_0=(1+U)^2(1+\ell^2)=2+2U-U^2+U^4$.
As $2+U\le L_0\le3$,
$U^2/8-A B_*^2\ge U^3/24$. For $U\ge2\Delta$ this is at least
$\Delta^3/3$. For $U<2\Delta$ use $\Delta^2-U^2/8\ge\Delta^2/2$.

\emph{Attainment.}
Take independent fair signs $i,j$. With probability $A$ use
\[
 (u,f,g)=(Ui,(F-B_*)j,-B_*ij)
\]
and otherwise use the zero table in these coordinates.
On the active component $v=\ell Fj$ and $w=0$.
A homogeneous population uses $(Ui,0,0)$ with probability $A$
and $(0,Fj,0)$ otherwise. Every first and third moment vanishes,
as do mixed second moments. The two second moments that can be
nonzero agree by $1-A=A\ell^2$. The alternative variance is $A B_*^2$.
This also illustrates the difference between exact matching on three
visits and approximate matching on four. The fourth moments of $v$ differ by
$A\ell^2(1-\ell^2)F^4$, of order $U$.
\end{proof}

\subsection{A fourth moment detects the price of matching triples}

At the maximum in Proposition~\ref{prop:triples}, the alternative
puts slightly more than half its mass on active groups. This makes a
difference to the fourth moment of the baseline. The next bound applies
to every pair of populations, regardless of how its atoms are chosen.

\begin{proposition}\label{prop:mixed}
For $0<U\le1/256$,
\begin{equation}\label{eq:mixed}
             (\Delta^2-B_*^2/2)_+\lesssim d_3+U^2d_4+U^4 .
\end{equation}
\end{proposition}
\begin{proof}
Keep the normalization and notation of the preceding proof.
If $q\le\ell^2/2+3\eps$, \eqref{eq:qfloor} suffices. Otherwise
\eqref{eq:near} holds. Consider
\[
 P=\ell^4(1-X^2)-2\ell^2(V^2-H^2)+V^4-4\ell zXV^3 .
\]
On the null $H=XV$, which gives
\[
 P=(1-X^2)(\ell^2-V^2)^2+(XV^2-2\ell zV)^2-4\ell^2 z^2V^2
    \ge-100U^2 .
\]
In the first two terms of $P$ the absolute coefficient sum as a polynomial
in $u,v,w$ is $O(U^{-2})$. In the last two it is $O(1)$ since
$|z|/U\le5$. Consequently
\begin{equation}\label{eq:mixnull}
                 \E_1 P\ge -100U^2-C(d_3/U^2+d_4).
\end{equation}

To bound the same expectation from above, write
\begin{align*}
 P&=\ell^4-2\ell^2D^2+4\ell^2HD+W-4\ell zXV^3,\\
 W&=(1-X^2)V^2(V^2-2\ell^2)+X^2(V^4-\ell^4).
\end{align*}
Use $X^2(V^4-\ell^4)=2V^2(X^2V^2-\ell^2X^2)-X^2(V^2-\ell^2)^2$
and $X^2V^2\le T^2+2(UH+\ell z)XV$. Then
\begin{align*}
 W-4\ell zXV^3
 &\le(1-X^2)V^2(V^2-2\ell^2)+2V^2(T^2-\ell^2X^2)\\
 &\hspace{10mm}+4UHXV^3-X^2(V^2-\ell^2)^2 .
\end{align*}
By \eqref{eq:T} the first line is at most $4UH^2V^2$, since
$V^2\le 3/2$ and $V^2-2\ell^2+18U\le0$. The second line is at most
$4U\ell^2 HXV+2UH^2V^2$, by completing the square in
$X(V^2-\ell^2)$ and using $2U\le1$. Hence, using $HXV=H^2-HD$,
\[
 P\le\ell^4-2\ell^2 D^2+4\ell^3HD+13UH^2 .
\]
Take expectations under the alternative. Equations~\eqref{eq:twoineq}
and~\eqref{eq:near} give
$\E_1 P\le\ell^4-2\ell^2q+4\eps+39U^2$.
Combining this with \eqref{eq:mixnull} and \eqref{eq:qfloor} proves
\eqref{eq:mixed}. The centering term in $P$ is what keeps the quartic
coefficients bounded while still accommodating an unknown common effect.
\end{proof}

\subsection{Two populations with almost invisible triples}

The converse uses the same signs as the construction in
Proposition~\ref{prop:triples}. We vary the probability of the active
component. This trades closer agreement on triples against a larger
discrepancy on higher orders. The separation of the two axes at exact
matching comes from the broad-width prior in the CausalSmith record~\cite{record}.

\begin{proposition}\label{prop:almost}
Let $\Delta\le1/1024$. In each of the following cases there are
populations satisfying the two hypotheses and matching through order
two. The entries give upper bounds up to universal factors. In the
middle two rows the quantities $b,d,e$ are from \eqref{eq:short}.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Range or construction & $d_3$ & $d_r$ for all $r\ge4$\\
\midrule
$2\Delta\le U\le2\sqrt2\Delta$ & $\Delta^2-U^2/8+\Delta^3$ & $\Delta^2$\\
Interval of \eqref{eq:short}, half mass & $d$ & $\Delta^2$\\
Interval of \eqref{eq:short}, variable mass & $b$ & $e$\\
$B_*\ge\sqrt2\Delta$ & $0$ & $\Delta^2$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
For the first three rows take $a=1/2$ except in the variable-mass
case, where $a=\min\{t,A\}$. Put
\[
 B=\Delta/\sqrt a,\qquad
 V_0=F-(1+U)B,\quad H_0=UF-(1+U)B,\quad
 V'=V_0\sqrt{a/(1-a)} .
\]
In all cases $1/2\le a\le A$, $B_*\le B\le\sqrt2\Delta$, $H_0\le0$
and $U\le 2\sqrt2\Delta/(1-2\sqrt2\Delta)<1/256$.
For independent fair signs $i,j$, the alternative takes
$(u,f,g)=(Ui,(F-B)j,-Bij)$ with probability $a$ and $(0,0,0)$
otherwise. Then $\Var(g)=aB^2=\Delta^2$, and on the nonzero component
$v=V_0 j$, $w=H_0 ij$.

Take the null $g=0$, $u=UiI$, $f=V'jJ$, with indicators $I,J$
independent of the signs and having probabilities
\[
 \PP(I=1)=a,\qquad \PP(J=1)=1-a,\qquad
 \PP(I=J=1)=\rho=\frac{(1-a)H_0^2}{U^2 V_0^2}.
\]
Here $V_0\le\ell F$ and $a/(1-a)\le1/\ell^2$, so $V'\le F$.
Also $V_0\ge0.49$, while $B/U\le1/\sqrt2$ gives
$|H_0|/U\le(1+U)/\sqrt2-1/2<0.22$. Thus $0\le\rho\le1-a\le a$
and the four joint probabilities are nonnegative.

The means vanish and all mixed second moments are zero. The $v^2$
moments agree by $(1-a)(V')^2=aV_0^2$, the $w^2$ moments by
$\rho U^2(V')^2=aH_0^2$, and the $u^2$ moments by construction.
The only surviving third moment is $uvw$, whose gap has magnitude
\[
 a|UV_0H_0-H_0^2|=a(1-U^2)B|H_0|
       \le (1+U)(\Delta^2-aB_*^2).
\]
For $a=1/2$ this yields the first two entries since
$U^2/8-B_*^2/2=O(U^3)$. For $a=\min\{t,A\}$ it gives the entry $b$.

For all higher orders, terms with an odd number of $u,w$ factors
vanish by flipping $i$. Every other monomial involving $u,w$ contains
at least two factors of size $O(U)$, hence has size $O(\Delta^2)$.
When $a=1/2$, pure $v$ moments coincide. Otherwise their differences
are $O(a-1/2)$ uniformly in the degree. Indeed
$|V'-V_0|\lesssim a-1/2$ for $1/2\le a\le A\le0.51$ and the powers
$x^r$ are uniformly Lipschitz on $[-1/2,1/2]$ since $r2^{1-r}\le1$.

Finally, for the last row replace $U$ in the half-mass construction
by $2\sqrt2\Delta/(1-2\sqrt2\Delta)\le U$. It is admissible and now
$H_0=\rho=0$, so all triples agree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
The dense assertion follows from Lemma~\ref{lem:endpoints}. In that
regime $R_3,R_4\le R_2$, so the displayed formulas also hold.
Otherwise, for $U\le2\Delta$, Proposition~\ref{prop:pairs} gives the
quadratic upper bound if $\delta_2>0$. For $U>0$ the proof of
Proposition~\ref{prop:triples} and Lemma~\ref{lem:characters} give
the cubic upper bound since $\Delta^2-U^2/8\ge\Delta^2/2$.
At $U=0$ the quadratic bound suffices. The construction following
Proposition~\ref{prop:pairs} gives the converse by \eqref{eq:low2}.

For $2\Delta\le U\le2\sqrt2\Delta$ use the same cubic argument with its
actual gap, together with the quartic upper bound.
Proposition~\ref{prop:almost} and \eqref{eq:low3} give the lower
bound.

For \eqref{eq:short}, the quartic test gives the first option. The
second follows from \eqref{eq:sharp3} when $b>0$. For the third, if
$d\le2C U^4$ for the constant $C\ge1$ in \eqref{eq:mixed}, then
$e=\Delta^2+d/B_*^2\lesssim\Delta^2$, since $U\asymp\Delta$ here.
The ordinary quartic test suffices. Otherwise either $d_3\gtrsim d$
or $d_4\gtrsim d/U^2\asymp e$. A common budget at least
$\max\{R_3(d),R_4(e)\}$ works for all pairs by the proof of
Lemma~\ref{lem:characters}.

For the lower bound, for $d_2=0$, $d_3\lesssim h$ and
$d_r\lesssim j$ for $r\ge4$, the same geometric sum as in
\eqref{eq:low3} gives, for $n\le K/2$,
\[
 \calD_n^2\lesssim K\{(n/K)^3h^2+(n/K)^4j^2\}.
\]
Thus the half-mass and variable-mass constructions give, respectively,
lower bounds of order $\min\{R_3(d),R_4\}$ and
$\min\{R_3(b),R_4(e)\}$. Since $b\le d$ and $e\ge\Delta^2$, the
larger of these two minima is exactly the minimum in \eqref{eq:short}.
Combining with the base cost $R_2$ proves this case.

When $B_*\ge\sqrt2\Delta$, take the last row of
Proposition~\ref{prop:almost} and use the universal fourth-order upper
bound.
\end{proof}

\section{Why four orders suffice at every width}\label{sec:four}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
First allow arbitrary population sizes. The fourth order always has
a gap. Indeed, the polynomial
\[
                (w-uv-c+cu^2)^2=(1-u^2)^2(g-c)^2
\]
has coefficient absolute sum at most $(2+2|c|)^2\le9$ in $u,v,w$.
Its null expectation is zero and the alternative expectation is at
least $9\Delta^2/16$. Hence
\begin{equation}\label{eq:quartic}
                          d_4\ge\Delta^2/16.
\end{equation}
In particular a finite passing integer exists.

There are $\binom{7}{3}-1=34$ nonconstant monomials in three variables
of degree at most four. Preserve their expectations and those of $g$
and $g^2$. By Carath\'eodory's theorem in dimension $36$, each population
can be replaced by a mixture of at most $37$ valid tables preserving
all these expectations. For the null take the convex hull only over
tables with its designated common effect. For general probability laws
the same argument applies by compactness, or by the moment representation
theorems of Richter and Bayer--Teichmann
\cite{caratheodory,richter,bayer}. Thus restricting the supports
does not change the criterion. This is the only reason for the number
$37$.

The upper bound follows immediately from the pair-dependent order
argument in Lemma~\ref{lem:characters}. For the converse suppose a
test works at $m$ observations. The base bound gives $R_2\lesssim m$.
If $\Delta\le1/1024$, Theorem~\ref{thm:rates} says that $m$ pays,
up to constants, at least one of the sufficient costs in its range.
Each such cost in the proof forces \eqref{eq:four} at a universal
multiple of $m$ for every pair. For the quartic option use
\eqref{eq:quartic}. In the dense case $R_4\le R_2$, so the same
argument applies. This is why the lower bounds through the short
interval were needed.

It remains to consider $\Delta\ge1/1024$. Set $t_0=10^8m$ and
$n=10^{24}m$. If some pair fails \eqref{eq:four} at this $n$ for
every $1\le r\le4$, then \eqref{eq:quartic} and failure at $r=4$
imply $t_0^4<K^3$. Consequently $t_0<K$, and $K\ge4096$ since
$t_0\ge R_2$ by Lemma~\ref{lem:endpoints}. For $r\le4$ the term of
order $r$ in $\calD_{t_0}^2$ is at most one by
Lemma~\ref{lem:characters}. Higher terms sum to at most
\[
 4K\sum_{r\ge5}\left(\frac{t_0}{rK}\right)^r
    \le 4\,\frac{t_0^4}{K^3}\sum_{r\ge5}2^{-r}\le 4.
\]
Lemma~\ref{lem:lower} now rules out a test at $m$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:algorithm}
For rational $\eta,\Delta$ and integer $K$ in \eqref{eq:box}, $n_4$ can be
found in time polynomial in the binary input length.
\end{corollary}
\begin{proof}
Failure at a specified $n$ is decidable by arithmetic and a fixed-size
system of polynomial equalities and inequalities over the reals.
Use $37$ triples $(u,f,g)$ and weights for each population, allowing
zero weights, and one variable $c$ for the common effect. Enforce
the two hypotheses, the box, and the simplex conditions. To require
failure at order $r$, impose $n^r$ times each squared monomial contrast
of degree at most $r$ strictly below $K^{r-1}$. The substitutions
$v=f+ug$, $w=g+uf$ leave the degree bounded independently of $K$.
This is a fixed-dimensional instance of real algebraic feasibility
\cite{renegar,moitra}. Coefficient bit lengths are polynomial in
those of the inputs and $n$. Since the condition is monotone and
$n=\lceil16K/\Delta^2\rceil$ passes by \eqref{eq:quartic}, binary
search proves the assertion.
\end{proof}

\section{Relation to earlier work and scope}\label{sec:related}

\paragraph{Sparse risk differences.}
Small counts can arise in three ways. A study may assign only a few
patients to each arm, successes may be rare even in large arms, or the
sample may miss an arm altogether. The first two settings have a long
history. Potthoff and Whittinghill~\cite{potthoff} test equality of
binomial probabilities, and Tarone~\cite{tarone} studies departures from
the binomial model. For risk differences, Lipsitz, Dear, Laird and
Molenberghs~\cite[eqs.~(11), (20)]{lipsitz} compare dispersion across
centres with sampling variation within them. Their calibration allows
the number of centres to grow while arm sizes stay small.
Lui and Kelly~\cite{luiKelly} study one-sided versions, Lui~\cite{lui}
uses a bootstrap, and Zhang, Yang and Cho~\cite{zhang} obtain variance
estimates from score intervals. Banerjee and Saha~\cite{bs} and
Banerjee, Saha and Das~\cite{banerjee} study likelihood-based tests.

Park and Gauran~\cite[Theorems~3.1 and~3.2]{park} allow unequal arm
sizes and rare successes. They centre a weighted dispersion of observed
risk differences and derive normal limits under conditions on the arm
sizes and success probabilities. Here both success probabilities lie in
$[1/4,3/4]$, yet a group may have no observed risk difference at all.
With $n$ records, at most $\lfloor n/2\rfloor$ groups can have both
arms represented. In every regime of the introductory example this is a
vanishing fraction of the $K$ groups over which we measure variation.

\paragraph{Subgroup and variance tests.}
Dai and Stern~\cite{dai} and Dai, Shen and Stern~\cite{dss} use
U-statistics for subgroup comparisons, with propensity reweighting in
observational studies. Their asymptotic calibration is useful when
strata are well represented. Dukes, Stensrud, Brioschi and
Hudson~\cite{dukes} study nonparametric homogeneity for policy-relevant
effects. The variance of conditional effects, especially inference at
zero, is the subject of work by Sanchez-Becerra~\cite{sanchez} and
Yu~\cite{yu}. Sun and Dubey~\cite{sun} study equality of regression
functions across populations. Armendariz and Huber~\cite{ah} compare
conditional average treatment effects across studies. Feng, Li and
Song~\cite{fls} use within-arm differences to remove a common functional
effect and test a marginal implication of individual homogeneity.
CausalSmith~\cite{cssmooth} studies the same unknown constant null
and standard deviation criterion on a continuous covariate space.
There the value of knowing the assignment probabilities depends on
separate H\"older conditions on the propensity, baseline mean and
effect. Here the groups have no prescribed relation to one another.
We instead vary how far each assignment probability can depart from
one half.

\paragraph{High-dimensional causal estimation.}
Zeng, Balakrishnan, Han and Kennedy~\cite{zeng} study adjustment with
many discrete covariate values. Their work includes estimation under
bounds on effect heterogeneity and a role for propensity-weighted
contrasts. A related CausalSmith working paper~\cite{csate} gives minimax
bounds for estimating the average effect when the maximal departure
from it is bounded. Neither the estimand nor the loss in that estimation
problem is the one in \eqref{eq:test}. Our lower constructions can hide
variation even while holding the population mean effect at zero.

\paragraph{Testing collections of distributions.}
The uniform sampling model of Levi, Ron and Rubinfeld~\cite{lrr,lrrmeans}
directly describes sampling an index and a symbol from the corresponding
distribution. Their work on similar means uses hidden populations
with matching moments. It asks about the diameter of a collection of
means and distance to that property. Here the contrast \eqref{eq:table}
is nonlinear and the separation is by variance.
The collision and moment arguments also belong to a tradition including
Valiant~\cite{valiant}, Paninski~\cite{paninski}, Acharya, Daskalakis and
Kamath~\cite{adk}, Aliakbarpour and Silwal~\cite{as}, and the polynomial
methods reviewed by Wu and Yang~\cite{wu}. In grouped mixture models,
the law of several records sharing a latent distribution plays a
central role in moment-space geometry~\cite{ks,lindsay},
identifiability~\cite{vs}, and estimation of a population
of parameters~\cite{tian,vinayak}. In the present experiment group sizes
arise from the occupancy counts of one sample. The weighting in
\eqref{eq:distance} couples their contribution to the desired test.

\paragraph{Conditional independence.}
For binary variables, $g=0$ in every group is conditional independence.
Canonne, Diakonikolas, Kane and Stewart~\cite{cdks} developed polynomial
estimation and minimax tests for that problem. See also the correction
of Kim~\cite{kim}, the calibration work of Kim, Neykov, Balakrishnan
and Wasserman~\cite{knbw} and the lower bounds of Seyfried, Mishra,
Sen and Tomamichel~\cite{sey}. A test of conditional independence alone
can reject the null of \eqref{eq:test} when every group has precisely
the same positive effect. Our restrictions on group frequencies,
propensities and arm means and our separation measure also differ.

\paragraph{Origin of the mathematical question.}
Tan and Syrgkanis~\cite{tan} describe the CausalSmith framework.
The CausalSmith research record on sparse strata~\cite{record} supplies the
bounds of Lemma~\ref{lem:endpoints}, a pair bound whenever
$\eta<\Delta/2$, a matching result in the dense regime and a matching
quartic bound when $2\Delta\le\eta(1-2\eta)$. We credit that work for
these results, for the use of the common-effect residual, and for the
broad-width matching strategy. We extend the analysis to the
intermediate cubic regime, the two critical ratios and the interval
where the accuracies at orders three and four must be traded against
each other. The four-order criterion gives a uniform answer to the
question posed there.

\paragraph{Limitations.}
The constants in our bounds are deliberately conservative. They do
not give calibrated numerical sample recommendations. For larger
signals outside Theorem~\ref{thm:rates}, obtaining an elementary formula
from Theorem~\ref{thm:four} would be useful. Unequal group weights,
unknown target weights and propensities known exactly to the analyst
lead to different experiments. All probability statements use
independent records.

\paragraph{Preparation and verification.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted with the
intermediate-regime and boundary analyses, signed half-mass
constructions, uniform criteria, proof checks, literature review,
exposition, and Lean formalization under the author's direction.
The Lean proofs establish the finite-sample comparisons underlying
Theorems~\ref{thm:rates}, \ref{thm:four} and \ref{thm:criterion},
including the minima over integer budgets and the support reduction
for finite populations. They use finite probability laws, real
arithmetic and explicit universal constants. For Proposition~\ref{prop:almost},
Lean bounds differences in individual word probabilities. These suffice
for the sample size lower bounds. The paper separately proves the uniform
bounds on monomial contrasts for all $r\ge4$. Other arguments outside
Lean include the extension to general populations by compactness, the
bit-complexity consequence in Corollary~\ref{cor:algorithm}, the illustrative
asymptotic substitutions and the potential-outcome interpretation.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{8pt plus 1pt minus 1pt}
\bibitem{record}
CausalSmith (2026).
Minimax testing of risk-difference homogeneity across sparse
strata with uncertain propensities.
Research record banked 1 October 2026.
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/CausalSmith/doc/research/_bank/downgraded/stat_sparsecell_propwidth_homogeneity_v1/run_digest.json}{summary}
and \href{https://huggingface.co/datasets/jytan12/causalsmith-runs/blob/e81c31bc0573e25405e95d711b481c8e54b87783/downgraded/stat_sparsecell_propwidth_homogeneity_v1.tar.zst}{archive}.

\bibitem{tan}
J.~Tan and V.~Syrgkanis (2026).
CausalSmith: A formally grounded, self-improving agentic framework
for automated research in causal inference.
\href{https://arxiv.org/abs/2607.22511}{arXiv:2607.22511}.

\bibitem{paninski}
L.~Paninski (2008).
A coincidence-based test for uniformity given very sparsely sampled
discrete data.
\href{https://doi.org/10.1109/TIT.2008.928987}{\emph{IEEE Transactions
on Information Theory} \textbf{54}, 4750--4755}.

\bibitem{lipsitz}
S.~R. Lipsitz, K.~B.~G. Dear, N.~M. Laird and G.~Molenberghs (1998).
Tests for homogeneity of the risk difference when data are sparse.
\href{https://doi.org/10.2307/2534003}{\emph{Biometrics} \textbf{54}, 148--160}.

\bibitem{luiKelly}
K.-J. Lui and C.~Kelly (2000).
A revisit on tests for homogeneity of the risk difference.
\href{https://doi.org/10.1111/j.0006-341X.2000.00309.x}{\emph{Biometrics}
\textbf{56}, 309--315}.

\bibitem{lui}
K.-J. Lui (2005).
A simple test of the homogeneity of risk difference in sparse data:
An application to a multicenter study.
\href{https://doi.org/10.1002/bimj.200410150}{\emph{Biometrical Journal}
\textbf{47}, 654--661}.

\bibitem{zhang}
L.~Zhang, H.~Yang and I.~Cho (2009).
Test homogeneity of risk difference across subgroups in clinical trials.
\href{https://doi.org/10.1080/10543400802527874}{\emph{Journal of
Biopharmaceutical Statistics} \textbf{19}, 67--76}.

\bibitem{park}
J.~Park and I.~I. Gauran (2019).
Testing the homogeneity of risk differences with sparse count data.
\href{https://doi.org/10.1080/02331888.2019.1675162}{\emph{Statistics}
\textbf{53}, 1306--1328}.

\bibitem{bs}
S.~Banerjee and K.~Saha (2022).
\href{https://0633e92166c0a27ea1aa-ab47878a9e45eb9e2f15be38a59f867e.ssl.cf1.rackcdn.com/JTJLFYSY-2258788-908631-Upload-1669674605.pdf}{Alternative test procedures for testing homogeneity of the risk difference
in multiple comparative trials}.
\emph{Proceedings of the Joint Statistical Meetings}, Biometrics Section.

\bibitem{banerjee}
S.~Banerjee, K.~K. Saha and K.~P. Das (2026).
Testing the homogeneity of risk difference in a multi-center clinical
trial with binary data.
\href{https://doi.org/10.1007/s42519-026-00561-8}{\emph{Journal of Statistical
Theory and Practice} \textbf{20}, article 52}.

\bibitem{potthoff}
R.~F. Potthoff and M.~Whittinghill (1966).
Testing for homogeneity: I. The binomial and multinomial distributions.
\href{https://doi.org/10.1093/biomet/53.1-2.167}{\emph{Biometrika}
\textbf{53}, 167--182}.

\bibitem{tarone}
R.~E. Tarone (1979).
Testing the goodness of fit of the binomial distribution.
\href{https://doi.org/10.1093/biomet/66.3.585}{\emph{Biometrika}
\textbf{66}, 585--590}.

\bibitem{dai}
M.~Dai and H.~S. Stern (2022).
A U-statistic-based test of treatment effect heterogeneity.
\href{https://doi.org/10.1080/10485252.2022.2025804}{\emph{Journal of
Nonparametric Statistics} \textbf{34}, 141--163}.

\bibitem{dss}
M.~Dai, W.~Shen and H.~S. Stern (2023).
Nonparametric tests for treatment effect heterogeneity in observational
studies.
\href{https://doi.org/10.1002/cjs.11728}{\emph{Canadian Journal of
Statistics} \textbf{51}, 531--558}.

\bibitem{dukes}
O.~Dukes, M.~J. Stensrud, R.~Brioschi and A.~Hudson (2026).
Nonparametric tests of treatment effect homogeneity for policy-makers.
\href{https://doi.org/10.1080/01621459.2026.2670746}{\emph{Journal of the
American Statistical Association}, online publication}.

\bibitem{sanchez}
A.~Sanchez-Becerra (2023).
Robust inference for the treatment effect variance in experiments using
machine learning. \href{https://arxiv.org/abs/2306.03363}{arXiv:2306.03363}.

\bibitem{yu}
F.~Yu (2026).
A variance-based test for heterogeneous treatment effects.
\href{https://arxiv.org/abs/2607.17451}{arXiv:2607.17451}.

\bibitem{ah}
A.~Armendariz and M.~Huber (2026).
Testing effect homogeneity and confounding in high-dimensional
experimental and observational studies.
\href{https://arxiv.org/abs/2602.19703}{arXiv:2602.19703}.

\bibitem{fls}
Y.~Feng, J.~Li and X.~Song (2026).
Testing treatment effect heterogeneity with functional outcomes.
\href{https://arxiv.org/abs/2610.23397}{arXiv:2610.23397}.

\bibitem{sun}
A.~Sun and P.~Dubey (2026).
Neyman-orthogonal kernel tests for equality of regression functions with
implications for causal inference.
\href{https://arxiv.org/abs/2612.25940}{arXiv:2612.25940}.

\bibitem{cssmooth}
CausalSmith (2026).
Testing treatment effect homogeneity under finite conditional moments.
\href{https://causalsmith.org/papers/stat_finitep_homogeneity_densegamma_v1/}{CausalSmith working paper CSWP-2026-041}, version~3, 4 October 2026.

\bibitem{zeng}
Z.~Zeng, S.~Balakrishnan, Y.~Han and E.~H. Kennedy (2024, revised 2026).
Causal inference with high-dimensional discrete covariates.
\href{https://arxiv.org/abs/2405.00118v3}{arXiv:2405.00118v3}.

\bibitem{csate}
CausalSmith (2026).
A minimax bracket for average treatment effect estimation with discrete
adjustment and bounded heterogeneity.
\href{https://doi.org/10.5281/zenodo.22882659}{CausalSmith working paper CSWP-2026-013}, version~2, 27 August 2026.

\bibitem{lrr}
R.~Levi, D.~Ron and R.~Rubinfeld (2013).
Testing properties of collections of distributions.
\href{https://theoryofcomputing.org/articles/v009a008/}{\emph{Theory of
Computing} \textbf{9}, 295--347}.

\bibitem{lrrmeans}
R.~Levi, D.~Ron and R.~Rubinfeld (2014).
\href{https://doi.org/10.1137/120903737}{Testing similar means}.
\emph{SIAM Journal on Discrete Mathematics} \textbf{28}, 1699--1724.

\bibitem{valiant}
P.~Valiant (2011).
\href{https://doi.org/10.1137/080734066}{Testing symmetric properties
of distributions}. \emph{SIAM Journal on Computing} \textbf{40}, 1927--1968.

\bibitem{adk}
J.~Acharya, C.~Daskalakis and G.~Kamath (2015).
\href{https://arxiv.org/abs/1507.05952}{Optimal testing for properties
of distributions}. \emph{Advances in Neural Information Processing Systems}
\textbf{28}, 3591--3599.

\bibitem{as}
M.~Aliakbarpour and S.~Silwal (2020).
Testing properties of multiple distributions with few samples.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2020.69}{\emph{ITCS}, article 69}.

\bibitem{wu}
Y.~Wu and P.~Yang (2020).
Polynomial methods in statistical inference: Theory and practice.
\href{https://doi.org/10.1561/0100000095}{\emph{Foundations and Trends in
Communications and Information Theory} \textbf{17}(4), 402--586}.
\href{https://arxiv.org/abs/2104.07317}{arXiv:2104.07317}.

\bibitem{ks}
S.~Karlin and W.~J. Studden (1966).
\emph{Tchebycheff Systems: With Applications in Analysis and Statistics}.
Interscience Publishers, New York.

\bibitem{lindsay}
B.~G. Lindsay (1995).
\emph{Mixture Models: Theory, Geometry and Applications}.
NSF-CBMS Regional Conference Series in Probability and Statistics \textbf{5},
Institute of Mathematical Statistics.

\bibitem{vs}
R.~A. Vandermeulen and C.~D. Scott (2016).
An operator theoretic approach to nonparametric mixture models.
\href{https://arxiv.org/abs/1607.00071}{arXiv:1607.00071}.

\bibitem{tian}
K.~Tian, W.~Kong and G.~Valiant (2017).
\href{https://papers.nips.cc/paper_files/paper/2017/hash/bc4e356fee1972242c8f7eabf4dff517-Abstract.html}{Learning populations of parameters}.
\emph{Advances in Neural Information Processing Systems} \textbf{30}, 5778--5787.

\bibitem{vinayak}
R.~K. Vinayak, W.~Kong, G.~Valiant and S.~Kakade (2019).
Maximum likelihood estimation for learning populations of parameters.
\href{https://proceedings.mlr.press/v97/vinayak19a.html}{\emph{ICML},
PMLR \textbf{97}, 6448--6457}.

\bibitem{cdks}
C.~L. Canonne, I.~Diakonikolas, D.~M. Kane and A.~Stewart (2018).
Testing conditional independence of discrete distributions.
\href{https://doi.org/10.1145/3188745.3188857}{\emph{STOC}, 735--748}.
\href{https://arxiv.org/abs/1711.11560}{arXiv:1711.11560}.

\bibitem{kim}
I.~Kim (2022).
Comments on testing conditional independence of discrete distributions.
\href{https://arxiv.org/abs/2207.02819}{arXiv:2207.02819}.

\bibitem{knbw}
I.~Kim, M.~Neykov, S.~Balakrishnan and L.~Wasserman (2024).
Conditional independence testing for discrete distributions: Beyond $\chi^2$- and $G$-tests.
\href{https://doi.org/10.1214/24-EJS2315}{\emph{Electronic Journal of Statistics}
\textbf{18}, 4767--4794}.
\href{https://arxiv.org/abs/2308.05373}{arXiv:2308.05373}.

\bibitem{sey}
J.~Seyfried, N.~Mishra, S.~Sen and M.~Tomamichel (2026).
Optimal sample complexity lower bounds on conditional independence testing.
\href{https://proceedings.mlr.press/v336/seyfried26a.html}{\emph{COLT},
PMLR \textbf{336}, 5828--5873}.

\bibitem{caratheodory}
C.~Carath\'eodory (1907).
\href{https://doi.org/10.1007/BF01449883}{\"Uber den Variabilit\"atsbereich
der Koeffizienten von Potenzreihen, die gegebene Werte nicht annehmen}.
\emph{Mathematische Annalen} \textbf{64}, 95--115.

\bibitem{richter}
H.~Richter (1957).
\href{https://doi.org/10.1007/BF02808864}{Parameterfreie Absch\"atzung
und Realisierung von Erwartungswerten}.
\emph{Bl\"atter der DGVFM} \textbf{3}, 147--162, Satz~4.

\bibitem{bayer}
C.~Bayer and J.~Teichmann (2006).
\href{https://doi.org/10.1090/S0002-9939-06-08249-9}{The proof of
Tchakaloff's theorem}.
\emph{Proceedings of the American Mathematical Society}
\textbf{134}, 3035--3040, Corollary~2 and Remark~2.

\bibitem{renegar}
J.~Renegar (1992).
\href{https://doi.org/10.1016/S0747-7171(10)80003-3}{On the computational
complexity and geometry of the first-order theory of the reals. Part~I}.
\emph{Journal of Symbolic Computation} \textbf{13}, 255--299.

\bibitem{moitra}
A.~Moitra.
\href{https://people.csail.mit.edu/moitra/docs/bookexv2.pdf\#page=27}{\emph{Algorithmic
Aspects of Machine Learning}}, draft, Theorem~2.2.5.
\end{thebibliography}
\endgroup
\end{document}